\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=24mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm,booktabs,enumitem,microtype}
\usepackage{xcolor,fancyhdr}
\usepackage[unicode,breaklinks=true,colorlinks=true]{hyperref}
\definecolor{deep}{HTML}{173F50}
\definecolor{accent}{HTML}{00676D}
\hypersetup{linkcolor=deep,urlcolor=accent,citecolor=accent,pdfauthor={Zhonghan Wang},pdfsubject={Equilibrium heat transport in periodic hard-point gases and inverse-square chains}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\allowdisplaybreaks[2]
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}

\newcommand{\papertitle}[2]{%
\hypersetup{pdftitle={#1}}%
\thispagestyle{plain}\noindent{\sffamily\small\bfseries\color{accent} TRANSPORT AND EQUILIBRIUM\hfill PREPRINT}\par
\vspace{5pt}\hrule\vspace{14pt}
\noindent{\LARGE\bfseries\color{deep}\raggedright #2\par}
\vspace{12pt}\noindent{\large Zhonghan Wang}\hfill{\small 3 January 2027}\par
\vspace{4pt}}

\numberwithin{equation}{section}
\newcommand{\cH}{\mathcal H}
\newcommand{\cB}{\mathcal B}
\newcommand{\cF}{\mathcal F}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\cI}{\mathcal I}
\newcommand{\cL}{\mathcal L}
\newcommand{\cE}{\mathcal E}
\newcommand{\Trn}{\mathsf S}
\newcommand{\ord}{\mathrm{ord}}
\newcommand{\Dom}{\operatorname{Dom}}

\newcommand{\ii}{\mathrm i}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{doi:#1}}}
\newcommand{\LogL}{\log(2+L)}
\newcommand{\wave}{\mathbb T}
\begin{document}
\papertitle{Lower bounds on heat transport in periodic hard-point gases and inverse-square chains}%
{Lower bounds on heat transport in periodic hard-point gases and inverse-square chains}

\begin{abstract}
We bound the low-frequency Green--Kubo integral from below for two
deterministic systems on the line. For elastically colliding point
particles with any fixed periodic list of positive masses, the energy
current orthogonal to total momentum has a Laplace integral at least
$c\,s^{-1/5}\log^{-1/5}(2/s)$. For chains with repulsive inverse-square
interactions within cells of stretches, the pressure-corrected current
satisfies the bound $c\,s^{-1/5}\log^{-2/5}(2/s)$. A virial identity
controls the pressure error in a quadratic test observable. Its
remaining derivative involves the heat current itself. We estimate
this term at small wave numbers using a logarithmic position operator
for smooth truncated forces and two-sided localization of collision
histories for hard points. We also compare the collision and particle
currents and obtain a bound on hard-point rings at zero total momentum
and fixed length. No rate of mixing is assumed.
\end{abstract}

\section{Currents and results}\label{sec:results}

The equilibrium energy current can have a persistent component for a
simple reason. If $P$ denotes conserved momentum and $B$ a current,
the projection of $B$ on $P$ contributes
$|[P,B]|^2/(s[P,P])$ to its Laplace integral at frequency $s>0$.
Here brackets denote covariances summed over space. The bound of
Prosen and Campbell \cite{PC} exploits the overlap of the lattice
energy current with momentum at nonzero pressure.
A separate question concerns transport after convection has been
removed. Narayan and Ramaswamy \cite{NR} discuss this distinction in
hydrodynamic terms. We work directly with microscopic observables
whose overlap with momentum is zero.

For alternating hard-point masses, Casati and Prosen \cite{CP}
studied the dependence on the initial thermodynamic constraint.
In particular, their isobaric response includes a correction to the
current autocorrelation. Grassberger, Nadler and Yang \cite{GNY}
measured equilibrium current correlations at zero total momentum and
observed substantial finite-size effects. Our finite-volume result
specifies both the ensemble and the time scale. The bounds below
concern equilibrium response. They do not identify a sharp exponent
or a conductivity for a chain coupled to two reservoirs.

\subsection{Normalization}

A cell $j\in\Z$ consists of $d\ge1$ successive particles of masses
$m_1,\ldots,m_d>0$, repeated in this order. Write
\[
 M=\sum_{i=1}^d m_i,\qquad v_{ji}=p_{ji}/m_i,\qquad
 u_j=v_{j1},\qquad P_j=\sum_i p_{ji},\qquad
 e_j=\sum_i p_{ji}^2/(2m_i).
\]
The stretch $x_{ji}>0$ is the distance from particle $(j,i)$ to its
right neighbour. The neighbour of $(j,d)$ is $(j+1,1)$.
Put $r_j=\sum_i x_{ji}$, $\ell=\E r_j$ and $R_j=r_j-\ell$.
Temperature is one. The momenta are independent centred Gaussians
of variances $m_i$, independent of all stretches. The cells are
independent and identically distributed. We write $f^\circ=f-\E f$.

Let $\Trn$ shift observables one cell to the right and $U_t$ evaluate
them along the flow at time $t$. We omit the index 0 of a field.
For complex observables set
\begin{equation}\label{eq:bracket}
 [f,g]=\sum_{j\in\Z}\E\bigl(\overline{f^\circ}\,\Trn^j g^\circ\bigr),
 \qquad K_B(s)=\int_0^\infty e^{-st}[B,U_t B]\dd t .
\end{equation}
The currents $B$ used here are real. The spatial sum is taken first,
at fixed time. We prove its absolute convergence and give the spectral
interpretation of the integral below. The normalization is per cell.
For a spatially integrated particle current the normalization per unit
length entails division by $\ell$.

\subsection{Hard points}

The stretches are independent exponentials of rate $\tau>0$, so
$\ell=d/\tau$. Between elastic contacts the velocities are constant.
At contact both particles occupy the same point, so the energy
exchanged at that instant travels zero spatial distance. The spatial
current with its momentum component removed is
\begin{equation}\label{eq:Q}
 Q_j=\sum_i v_{ji}\frac{p_{ji}^2}{2m_i}-\eta P_j,\qquad
 \eta=\frac{3d}{2M}.
\end{equation}
Indeed, the covariance of the first term with $P_j$ is $3d/2$,
and $\E P_j^2=M$. Keeping the first term alone would add
$\eta^2 M/s$ to $K_Q(s)$. We use the conserved density
$E_j=e_j-d/2+\tau R_j$.

\begin{theorem}[Periodic hard-point gas]\label{thm:hard}
For every fixed mass list and $\tau>0$ there are $c,s_0>0$ such that
\begin{equation}\label{eq:hardbound}
 K_Q(s)\ge c\,s^{-1/5}\log^{-1/5}(2/s),\qquad 0<s<s_0 .
\end{equation}
On a ring of $N$ cells condition the equilibrium state on length $N\ell$
and zero total momentum. Let $K_N^0(s)$ be the Laplace integral of
the autocorrelation of $\sum_{j=1}^N\sum_i v_{ji}p_{ji}^2/(2m_i)$,
divided by $N$. Then
\begin{equation}\label{eq:ring}
 \lim_{N\to\infty}K_N^0(s)=K_Q(s)\quad(s>0),\qquad
 K_N^0(1/N)\ge c N^{1/5}\log^{-4/5}(2+N)
\end{equation}
for all sufficiently large $N$ in the inequality. Both statements
also hold if the kinetic energy is fixed at $(Nd-1)/2$ or $Nd/2$.
\end{theorem}

\subsection{Inverse-square interactions}

For $x\in(0,\infty)^d$ take a finite sum
\begin{equation}\label{eq:V}
 U(x)=\sum_{\alpha=1}^q A_\alpha(\xi_\alpha\cdot x)^{-2},
 \qquad V(x)=U(x)+\tau\sum_i x_i,\quad \tau>0 .
\end{equation}
All $A_\alpha>0$, each $\xi_\alpha$ is nonzero and nonnegative
componentwise, and the list includes every coordinate vector.
The density of the stretches in a cell is proportional to $e^{-V(x)}$.
This includes the nearest-neighbour inverse-square chain for $d=1$.
The allowed interactions can couple stretches of the same cell.
Set $F_{ji}=\partial_i V(x_j)$, $F_j=F_{jd}$ and
\begin{equation}\label{eq:smoothflow}
 \dot x_{ji}=v_{j,i+1}-v_{ji},\qquad
 \dot p_{ji}=F_{ji}-F_{j,i-1},\qquad
 E_j=(e_j+V(x_j))^\circ,\qquad J_j=-F_j u_{j+1}.
\end{equation}
Indices across a cell boundary follow the particle order. Adding
$\tau\sum_i x_i$ leaves the equations unchanged. It subtracts
$\tau u_{j+1}$ from the outgoing energy current computed with $U$.
Integration by parts gives $\E F_{ji}=0$, so $[P,J]=0$.
The uncorrected current $J+\tau u_1$ has momentum overlap $\tau$
and its projection on momentum alone contributes $\tau^2/(Ms)$.
The local energy equation is $\dot E_j=J_{j-1}-J_j$.

\begin{theorem}[Inverse-square chains]\label{thm:soft}
For every fixed choice of parameters in \eqref{eq:V} and of the
positive masses, there are $c,s_0>0$ such that
\begin{equation}\label{eq:softbound}
 K_J(s)\ge c\,s^{-1/5}\log^{-2/5}(2/s),\qquad 0<s<s_0 .
\end{equation}
\end{theorem}

For hard points at temperature $\Theta>0$, divide velocities by
$\sqrt\Theta$ and multiply time by $\sqrt\Theta$. For the inverse-square
chain divide momenta and distances by $\sqrt\Theta$, leaving time
unchanged. The rescaled coefficients are $A_{\alpha,\mathrm{ph}}/\Theta^2$
and $\tau_{\mathrm{ph}}/\sqrt\Theta$. These changes preserve the
exponents at fixed positive temperature.

\paragraph{How the estimates fit together.}
We construct the time groups and their spatial Fourier fibres first.
A quadratic test made from momentum and a linear combination of
stretch and energy has a nonzero pairing with the heat current.
The pressure in its derivative can be replaced by this linear
combination up to a controlled error and a time derivative.
A second correction deals with a differentiated energy density.
It costs a time integral of the current at wave numbers of order
$L^{-1}$, where $L$ is the width of the test. Sections
\ref{sec:gauge} and \ref{sec:anchor} bound that cost by the
unknown zero-wave-number response. Section \ref{sec:test} closes
the resulting quadratic inequality. Constants below may depend on
the fixed system parameters. We write $\lesssim$ for an upper bound
up to such a constant, and indicate additional dependencies when
needed.

\section{Construction and localization of the flows}\label{sec:flows}

We couple boxes by using the same initial cells in their intersection.
Unless specified otherwise a box closes periodically, with the total
length allowed to fluctuate at time zero. The notation $\|\cdot\|_{p,\ord}$
refers to the ordinary equilibrium $L^p$ norm. A superscript $(R)$
denotes evaluation on a box with $R$ cells of buffer on either side of
a fixed local support. Define
\[
 \lambda_{\rm s}(R)=\log(2+R),\qquad
 \lambda_{\rm h}(R)=\sqrt{\log(2+R)} .
\]
A subscript $\rm s$ refers to inverse-square forces and $\rm h$ to
hard points. We will use the following form of localization, with
$\lambda$ chosen accordingly. For each prescribed $D>0$ and
$1\le p<\infty$,
\begin{equation}\label{eq:local}
 \sup_{|t|\le c_{D,p} R/\lambda(R)}
 \|U_t f-(U_t f)^{(R)}\|_{p,\ord}\le C_{f,D,p}R^{-D}.
\end{equation}
We establish this for the local fields and fixed-degree products
used below, including the indicated impulse integrals. The constant
in the time window may be decreased a finite number of times.

\subsection{Inverse-square forces}

In a finite box the energy $\sum_j(e_j+V(x_j))$ has compact
sublevel sets in the open phase space. The vector field is a
constant skew matrix times the energy gradient. It preserves energy,
volume and the product Gibbs law, and the flow exists for all time.
Every fixed power of the velocities, stretches and inverse stretches
is integrable. This applies also to the finitely many derivatives of
the forces used below.

Compare boxes with buffers $R$ and $2R$. An exponential moment of
the initial cell energy bounds both total energies by $C R$ outside
a set of probability $O(e^{-cR})$. Throughout the motion this gives
$|v_{ji}|\le C\sqrt R$ and $x_{ji}\le C R$. At a deterministic time,
stationarity and the individual repulsions give
$\Pr(x_{ji}<z)\le C e^{-c/z^2}$ for small $z$. On a time grid of
mesh $R^{-3}$ in $[-R,R]$, use this estimate with
$2a_R=2c_0/\sqrt{\log(2+R)}$. There are $O(R^5)$ particle--time
pairs. By choosing $c_0$ small, the probability of failure is at most
$C_B R^{-B}$ for any prescribed $B$. Between grid points the velocity
bound then gives $x_{ji}\ge a_R$.

On the straight segment between the states of a common cell the
Hessian of $V$ has norm $O(\log^2(2+R))$. For the difference of
two trajectories write
$z_j=\lambda_{\rm s}(R)|\delta x_j|+|\delta p_j|$, using Euclidean
norms within a cell. Away from the boundary,
\[
 z_j(t)\le z_j(0)+C\lambda_{\rm s}(R)
 \int_0^{|t|}\sum_{|i-j|\le1}z_i(\operatorname{sgn}(t)v)\dd v .
\]
The initial differences vanish there. The boundary cells are bounded
by a polynomial in $R$. To reach the observed support from them
requires at least $n=R-O_f(1)$ steps. Iteration bounds the difference
by a polynomial times
\[
 \sum_{m\ge n}\frac{(C|t|\lambda_{\rm s}(R))^m}{m!}
 \le 2^{-n}\exp(2C|t|\lambda_{\rm s}(R)).
\]
The same bound with another polynomial factor applies to the
observables by the mean value theorem. Take $c_{D,p}$ small and use
H\"older's inequality with the stationary $2p$ moments on the bad
event. This proves the comparison of successive boxes. Summing over
dyadic buffers gives \eqref{eq:local}, since the initial time window
fits in each larger one. This proof also compares boxes of comparable
sizes with any fixed positive fraction of their width as buffer.

For clarity, on any fixed time window the good-event estimates are
uniform in time. Summability along dyadic boxes yields almost sure
uniform convergence of the coordinates on that window. The limiting
stretches stay positive almost surely. Indeed, on a fixed window the
supremum of a given velocity has bounded moments of all fixed orders
uniformly in the box, by integrating the neighbouring forces and using
stationarity. Restrict this supremum and that of its neighbour to
be at most $B$. A stretch approaching zero would be at most
$2B\delta$ at a mesh point of spacing $\delta$ in the limit.
The union bound with the equilibrium tail tends to zero as
$\delta\downarrow0$, then let $B\to\infty$. The integral equations
thus pass to the limit on every fixed window and every cell.

\subsection{Hard-point billiards and impulse moments}

In this subsection use a single particle index $i$ around a ring
of $n$ particles, with $n$ a multiple of $d$. Write $I_i$ and $C_i$
for cumulative momentum and energy delivered to particle $i+1$ by
particle $i$, starting at zero. At a contact the two increments are
\begin{equation}\label{eq:impulse}
 \Delta I_i=\frac{2m_i m_{i+1}}{m_i+m_{i+1}}(v_i^--v_{i+1}^-),
 \qquad
 \Delta C_i=\Delta I_i\frac{p_i^-+p_{i+1}^-}{m_i+m_{i+1}} .
\end{equation}
Here the minus superscript denotes incidence. Thus $I_i$ is
nondecreasing in forward time and
$x_i\dd I_i=x_i\dd C_i=0$.

\begin{lemma}\label{lem:flux}
The finite ring has a stationary reversible flow with almost surely
finitely many collisions in bounded time intervals. For $T\ge0$,
\begin{align}
 \E I_i(T)&=\tau T,\qquad \E C_i(T)=0,\label{eq:flux}\\
 \Pr\{\max_i\sup_{|t|\le T}|v_i(t)|>V_*\}
 &\le Cn(1+T)e^{-c V_*^2} .\label{eq:speed}
\end{align}
For every fixed moment order the moments of $I_i(T)$ and of the
total variation of $C_i$ grow at most polynomially in $n,1+T$
for all sufficiently large $n$.
\end{lemma}

\begin{proof}
Free flight shears the stretch coordinates, preserving their sum.
At a regular collision the elastic map is a reflection in the
mass-weighted momentum coordinates. It preserves the Gaussian density
and reverses the relative velocity. Using the collision time, the
other stretches and the incident momenta as coordinates gives the
absolute Jacobian $v_i^--v_{i+1}^-$, the same on departure.
These facts prove invariance on each finite regular history.
After any such history the next grazing or simultaneous contact, or
a contact at a prescribed terminal time, has measure zero by the
linear free flight and absolute continuity. The departing pair
separates strictly.

Count only the first $k$ regular contacts up to time $T$. A point of
the incoming face together with its time has at most one regular
backward history to time zero. Integrating in the face coordinates
therefore bounds the expected count by
$T\tau\sum_i\E(v_i-v_{i+1})_+$, independently of $k$. The factor
$\tau$ is the density of a stretch at zero. Monotone convergence
excludes accumulation, and time reversal gives completeness in
both directions. This proves invariance on the full-measure set of
regular histories. The same integral, with a nonnegative mark on the
incoming face, gives the expected marked count with equality.
Indeed a short inward flight tube from a regular face has the
Jacobian just calculated. Fubini applied to the null set of bad
interior histories gives completeness for almost every face point,
using a countable union of tubes with positive rational lengths.

For $g=v_i-v_{i+1}$ the variance is $m_i^{-1}+m_{i+1}^{-1}$, and
$g$ is independent of the pair's centre-of-mass velocity.
Using $\E g_+^2=\E g^2/2$ in \eqref{eq:impulse} proves
\eqref{eq:flux}. A large velocity occurs initially or just after
some contact. In the face integral the extra factor $g_+$ costs only
a polynomial against the Gaussian tail, including after reflection.
This gives \eqref{eq:speed} in both time directions.

Let $\cE$ and $\cL$ be total kinetic energy and length.
Since $p_i(t)-p_i(0)=I_{i-1}(t)-I_i(t)$, integration by parts gives
\begin{align*}
 0\le \sum_i x_i(T)I_i(T)
 &=\int_0^T\sum_i(p_i(t)-p_i(0))v_i(t)\dd t
 \le 4T\cE,\\
 \max_i I_i(T)&\le 4T\cE/\cL+C\sqrt{n\cE},\\
 \int_0^T|\dd C_i|&\le C\sqrt{\cE}\,I_i(T).
\end{align*}
In the second line, the minimum is bounded by the weighted average
in the first line and the oscillation by $\sum_i|p_i(T)-p_i(0)|$.
The length is gamma distributed with shape $n$, independently of
$\cE$. Its negative moment of order $p$ is used only for $n>p$.
This controls impulses without any assumption on high moments of the
number of collisions.
\end{proof}

\subsection{Exact agreement on hard-point windows}\label{sec:exact}

Unwrap two rings on the line and align a segment with common initial
data. If both speed bounds are $V_*$, the world lines inside
$(a+V_*t,b-V_*t)$ coincide for $0\le t\le T$ whenever the initial
configurations agree in $(a,b)$. A line from outside the contracting
interval cannot enter it. Each next interior collision consequently
has the same time, location and outgoing velocities. Induction is
legitimate by Lemma \ref{lem:flux}, using only the finitely many
periodic copies that can reach the interval. A labelled target
initially farther than $3V_*T$ from both ends remains inside.
Include one extra neighbour to read boundary stretches and contacts.

A buffer of $R$ cells has initial length at least $cR$ except with
probability $Ce^{-c'R}$, by the Laplace transform of exponential
stretches. In the first two boxes take
$V_*=C_B\lambda_{\rm h}(R)$ in \eqref{eq:speed} and
$T=c_B R/\lambda_{\rm h}(R)$. Choose $C_B$ large and then $c_B$
small. In each dyadic enlargement use the corresponding speed bound
at the larger scale with the original time window. The summed
failure probability is $O_B(R^{-B})$. Thus the entire record in the
target window agrees exactly with the first box outside this event.
On countably many fixed supports and integer time windows the
records eventually agree almost surely. This defines the limiting
paths, including their impulses.

For moment estimates on a bad event use H\"older's inequality,
Lemma \ref{lem:flux} and the energy and length bounds on the two
boxes. All fixed products of the indicated coordinates, their
suprema on a unit interval, cumulative impulses and total variations
have at most polynomial moment costs before summing over boxes.
Taking $B$ sufficiently large proves \eqref{eq:local} for these
observations and gives finite moments of every fixed order in the
limit. Longer windows cost at most a polynomial by subdivision into
unit windows. In particular the mean fluxes \eqref{eq:flux} pass to
the limit. The same reasoning applies on negative time windows by
reversal.

\section{Spatial fibres and the variational inequality}\label{sec:fibres}

\subsection{From ordinary equilibrium to a fixed wave number}

Extend a finite-box group by the identity off the box.
Section \ref{sec:flows} gives strong convergence on a dense set of
bounded Lipschitz cylinder functions, uniformly for $t$ in compact
intervals. Isometry extends it to ordinary $L^2$. Passing to the
limit in products of the bounded operators, including $U_t U_{-t}$,
gives a strongly continuous unitary group. Continuity at zero for
the billiards uses the absence of a contact there almost surely.
Overlapping boxes give commutation with $\Trn$. The group preserves
products of bounded variables by the same limit, and of the
integrable products used below by moment bounds. These facts also
identify observations in shifted time windows with the corresponding
time translates.

Remove constants in ordinary $L^2$. Expand each cell space as
constants plus its orthogonal complement. The tensor expansion gives
an orthogonal sum over finite nonempty sets of occupied cells.
Let $\cH$ be the sum over sets with leftmost cell 0. For centred $f$
write
\[
 f=\sum_{n\in\Z}\Trn^n f_n,\qquad f_n\in\cH,\qquad
 f(k)=\sum_n e^{\ii nk} f_n,\qquad k\in\wave=\R/(2\pi\Z).
\]
The first sum is orthogonal. This Fourier transform is unitary onto
$L^2(\wave,\dd k/(2\pi);\cH)$, with $\Trn$ acting as $e^{\ii k}$.
We always subtract the mean before this transform. A function on
an interval of $m$ cells satisfies
\begin{equation}\label{eq:size}
 \sup_k\|f(k)\|\le \sum_n\|f_n\|\le \sqrt m\,\|f^\circ\|_{2,\ord}.
\end{equation}
Hence an approximation by increasing intervals with errors of
arbitrarily high inverse power gives an absolutely convergent
vector Fourier series, by expanding in dyadic differences.
In particular \eqref{eq:local} implies this property uniformly on
fixed time intervals. For two such fields the sum of the absolute
spatial covariances is bounded by the product of their two sums of
coefficient norms. Thus $[f,g]=\langle f(0),g(0)\rangle$, with
the first argument conjugated. We use $\|f\|_{\rm tr}=\|f(0)\|$.

For each $t$, commutation with spatial translation gives a fibre
action almost everywhere. More explicitly, apply the Fourier
transform to the images of a countable dense linear set of
constant sections from local left-anchored tests. Their pointwise
Gram matrices are preserved almost everywhere, since all their
Fourier coefficients are preserved by unitarity and commutation
with shifts. By \eqref{eq:size} and localization the image sections
are continuous, so the equality holds everywhere. Extend the
isometries by density. Their action on any continuous section
is continuous by uniform approximation with finite sums of scalar
functions times constant vectors. The group law and inverse therefore
hold at every $k$ for each pair of times. Compact-time uniform
approximation first on the dense tests gives strong continuity in
time. Write $U_t(k)=\exp(tA(k))$, where $A(k)$ is skew-adjoint.
At fixed $t$, $k\mapsto U_t(k)$ is strongly continuous.
We write $A$ for the ordinary generator.

\subsection{Domains and temporal integrals}

For the smooth flow, local coordinates, the forces and their products
here satisfy the ordinary time-integrated equations in every fixed
finite $L^p$. The derivatives have the same localization bounds by
Section \ref{sec:flows}. Products of a fixed number of time translates
have such bounds on compact time intervals by H\"older's inequality.
The ordinary time-integrated equations consequently pass to every
fibre by \eqref{eq:size}, first for finite boxes as approximations
of the integrands, then by uniform convergence. In particular the
Leibniz derivatives of these products are genuine fibre derivatives.

For hard points put
\begin{equation}\label{eq:sharp}
 f^\#=\int_0^1 U_t f\dd t,\qquad
 A f^\#=U_1 f-f .
\end{equation}
Use this identity also for an observation of the impulses in a unit
window when a further time average is needed. Shifts of the endpoint
of a window are continuous in every finite $L^p$ used here, by
absence of collisions at deterministic times and the higher moment
bounds on a larger window. Products of such averaged differentiable
variables obey the ordinary product rule, by taking difference
quotients in higher $L^p$. The same dyadic approximation as above
transfers the integrated rule and its continuous derivative to every
fibre. A time integral with a piecewise $C^1$ weight can likewise be
differentiated by translating the weight and keeping its boundary
terms. For these domain assertions parameters such as a cutoff time
or a support length are fixed before differentiation. We never
apply the generator to an instantaneous collision measure.

\subsection{Two spectral estimates}

For real $B$ as in \eqref{eq:bracket}, let $\mu_B$ be the spectral
measure of $B(0)$ for $-\ii A(0)$. Reality makes it symmetric. For
$s>0$ we have
\begin{equation}\label{eq:spectral}
 K_B(s)=\int_{\R}\frac{s}{s^2+\omega^2}\dd\mu_B(\omega)
   =s\|(s-A(0))^{-1}B(0)\|^2 .
\end{equation}
The Laplace integral exists because the covariance is bounded by
$\|B\|_{\rm tr}^2$. For $X\in\Dom A(0)$, moving the resolvent and
using skew-adjointness gives
\begin{equation}\label{eq:var}
 |\langle B(0),X\rangle|^2
 \le K_B(s)\bigl(s\|X\|^2+s^{-1}\|A(0)X\|^2\bigr).
\end{equation}
Indeed the second vector in the resulting pairing is $(s+A(0))X$,
whose squared norm is $s^2\|X\|^2+\|A(0)X\|^2$.

For a current $Y$ define
\begin{equation}\label{eq:NY}
 N_T=T^{-1}\int_0^T U_tY\dd t,\qquad
 Y_T=-\int_0^T(1-t/T)U_tY\dd t,\qquad Y=A Y_T+N_T.
\end{equation}
The last equation follows by integration by parts in the group.
For $L$ large we use
\begin{equation}\label{eq:scales}
 L^{-2}\le s\le L^{-1},\qquad T=c_*L/\lambda(L).
\end{equation}
In either model $c_*$ can be chosen small enough to localize both
time integrals within $L/100$ cells, with error $O_D(L^{-D})$ for
any prescribed $D$, in ordinary fourth norm and uniformly in fibre
norm. This follows by integrating \eqref{eq:local} and summing the
dyadic differences with \eqref{eq:size}, reserving extra powers for
the factor $T$ and the square root of support size. In the next two
sections we estimate their norms at small wave numbers. Throughout,
$|k|$ uses the representative in $[-\pi,\pi]$.

\section{Small wave numbers for inverse-square forces}\label{sec:gauge}

In this section set $\Lambda=\lambda_{\rm s}(L)=\LogL$.
For any fibre field define
\[
 D_{b,k}(f)=\|b(b-A(k))^{-1}f(k)\| .
\]
We will prove, for $s$ as in \eqref{eq:scales}, $s\le b\le1$ and
any prescribed $D$,
\begin{equation}\label{eq:transfer}
 D_{b,k}(J)\le C_D(b+\Lambda |k|)\sqrt{K_J(s)/s}
              +C_D\Lambda|k|+O_D(L^{-D}).
\end{equation}
The difficulty is that a derivative can introduce a new occupied
cell to the left. In the original anchored fibres even a bounded
Hessian gives no operator norm bound on the difference of the
generators. We change the identification of the fibres before
comparing them.

\subsection{A smooth truncation and its one-cell gap}

Put $h=c_D\Lambda^{-1/2}$. In each summand of \eqref{eq:V} replace
$y^{-2}$ below $h\sum_i\xi_{\alpha i}$ by its quadratic Taylor
polynomial at that point. Use the resulting $V_h$ on all of $\R^d$.
It is convex and $C^2$, agrees with $V$ for $\min x_i\ge h$,
and $\|\nabla^2 V_h\|_\infty\le C_D\Lambda^2$.
The individual coordinate terms give, for small $h$,
\begin{equation}\label{eq:trunctail}
 V_h(x)\ge c|x|-C,\qquad
 V_h(x)\ge c|x|-C+c/h^2\quad\text{if }\min_i x_i\le h.
\end{equation}
Indeed the polynomial for a coordinate $y\le h$ is
$h^{-2}+2h^{-3}(h-y)+3h^{-4}(h-y)^2$. Its linear and quadratic
terms dominate the negative part of $\tau y$. For positive coordinates
the pressure term supplies the linear tail. All other interaction
terms are nonnegative. The original measure has the analogous
small-coordinate bound on its domain. Thus the partition functions
differ by $O(e^{-c/h^2})$ and both densities agree up to a constant
ratio on the common core. All fixed moments of $V_h$ and its first
two derivatives are uniformly bounded. On the complement of the
core they cost only fixed powers of $h^{-1}$ and $1+|x|$ against
\eqref{eq:trunctail}.

We need a uniform Poincar\'e inequality despite the absence of
uniform strict convexity at large stretches. Let $\rho$ be the
one-cell density, including momenta, in either measure. It is
log-concave and $\rho(X)\le C e^{-a|X|}$ uniformly by the preceding
bounds and a fixed interior region of positive mass. For independent
$X,Y$ with this density set $Z=(1-u)X+uY$. On $0\le u\le1/2$
weighted Cauchy--Schwarz gives
\[
 |f(X)-f((X+Y)/2)|^2
 \le \epsilon^{-1}\int_0^{1/2}|X-Y|e^{\epsilon u|X-Y|}
                        |\nabla f(Z)|^2\dd u .
\]
Here $\int_0^{1/2}|X-Y|e^{-\epsilon u|X-Y|}\dd u\le1/\epsilon$.
Log-concavity gives
$\rho(X)\rho(Y)\le\rho(Z)\rho(X)^u\rho(Y)^{1-u}$.
Change $X$ to $Z$ with bounded Jacobian. For small fixed $\epsilon$,
the last two factors times the positive exponential are bounded by
$C e^{-a' u|Z-Y|-a'|Y|}$, since
$u|X-Y|\le u|X|+u|Y|$ and $1-u\ge1/2$.
Use $|X-Y|\le2|Z-Y|$, integrate first in $u$ and then in $Y$.
The other half of the segment gives the same bound. Consequently
\begin{equation}\label{eq:gap}
 \Var_\rho(f)\le C\int |\nabla f|^2\rho
\end{equation}
first on smooth tests, hence on the closed gradient form domain.

\subsection{A logarithmic position operator}

Use the truncated equilibrium space until indicated otherwise.
Let $N_j$ be the nonnegative self-adjoint operator of the closed
one-cell form
\[
 \Lambda^2\|\nabla_{p_j}f\|_{2,\ord}^2+
               \|\nabla_{x_j}f\|_{2,\ord}^2 .
\]
The kernel in that cell consists of constants, and on the orthogonal
complement $N_j\ge\gamma>0$ uniformly by \eqref{eq:gap}.
The operators on different cells strongly commute. On the space
with constants removed define
\begin{equation}\label{eq:position}
 \mathsf B=\sum_{j\in\Z}e^j N_j,\qquad X_{\rm pos}=\log\mathsf B .
\end{equation}
On each occupied set the sum is finite and strictly positive, so
joint spectral calculus and the orthogonal direct sum define both
operators. On the block anchored at $n$,
$\Trn^{-n} X_{\rm pos}\Trn^n=n+X_0$, where $X_0$ acts in $\cH$.
In particular $X_0\ge\log\gamma$. Although the global operator need
not be bounded below, its restriction to a finite box with constants
removed has a finite lower bound.

\begin{lemma}[Real wave-number comparison]\label{lem:gauge}
For the truncated group and its generator put
\[
 \widetilde U_t(k)=e^{\ii k X_0}U_t^h(k)e^{-\ii k X_0},\qquad
 \widetilde A(k)=e^{\ii k X_0}A^h(k)e^{-\ii k X_0}.
\]
All the $\widetilde A(k)$ have the same domain. Their differences
extend to bounded operators, with
\begin{equation}\label{eq:gen}
 \|\widetilde A(k)-\widetilde A(k')\|
 \le C_D\Lambda |k-k'|\qquad (k,k'\in\R).
\end{equation}
\end{lemma}

\begin{proof}
For this comparison take finite intervals with the skew couplings
across the two ends deleted in pairs. The resulting constant skew
matrix still preserves the product Gibbs law. This choice keeps
neighbouring exponential weights comparable. For fixed $h$ the
finite flows converge to the same infinite group as periodic boxes.
Indeed the vector field is globally Lipschitz with finite range.
The boundary terms missing from one flow have bounded ordinary
second moments by stationarity of both flows. Iterating the
neighbouring difference inequalities in $L^2$ from a boundary at
distance $n$ gives, on each fixed time interval, a constant times
$\sum_{m\ge n}(C_h|t|)^m/m!$ for a fixed Lipschitz test. The same
estimate allows the construction of the continuous fibres in
Section \ref{sec:fibres}.

Write $W_t$ for the finite group and restrict $\mathsf B$ to the
box. The gradient of $W_tf$ solves the transport equation with
additional matrix the transpose of the derivative of the velocity
field. In the coordinates
$(e^{j/2}\nabla_{x_j}, e^{j/2}\Lambda\nabla_{p_j})$ the block from
$\partial_p\dot x$ costs $C\Lambda$, and that from
$\partial_x\dot p$ costs $C_D\Lambda^2/\Lambda$. There are boundedly
many neighbours and the weight ratios are at most $e^{1/2}$.
The transport part drops out by stationarity. Differentiating the
squared gradient norm and applying Gronwall in both time directions
gives the form inequalities
\begin{equation}\label{eq:form}
 e^{-C_D\Lambda|t|}\mathsf B\le W_t^*\mathsf B W_t
                         \le e^{C_D\Lambda|t|}\mathsf B .
\end{equation}
Since the finite flow is $C^1$ with bounded derivative on compact
time intervals, the differentiation is valid first on smooth
compactly supported tests. Closure and the reverse inequality identify the form
domains.

Here are the domain details for taking logarithms. For positive
operators bounded below by a common positive number in the box,
form order reverses under $(B+v)^{-1}$, by the variational
formula for a positive inverse. Integrate the resolvent difference
using
\[
 \log y=\int_0^\infty\left((1+v)^{-1}-(y+v)^{-1}\right)\dd v .
\]
After subtracting the integrand at a common lower bound, monotone
convergence applies to the nonnegative forms. Applying this to
\eqref{eq:form} gives equal logarithmic form domains and a difference
of forms bounded in absolute value by $C_D\Lambda|t|\|f\|^2$.
Polarization gives a bounded self-adjoint perturbation. The operator
domains coincide as well, since representability of the form against
a fixed vector by a bounded functional is unchanged by this
perturbation. Thus
$\|W_t^* X_{\rm pos} W_t-X_{\rm pos}\|\le C_D\Lambda|t|$
for the extended difference. Integrating the difference of the
two exponential groups on the common domain gives
\begin{equation}\label{eq:comm}
 \|e^{\ii\theta X_{\rm pos}} W_t e^{-\ii\theta X_{\rm pos}}-W_t\|
       \le C_D\Lambda|\theta|\,|t|,\qquad \theta\in\R.
\end{equation}
The bound has no dependence on the lower spectral edge of the box.

On a vector of fixed support the position exponentials are
independent of the containing interval and preserve its support.
Taking the strong limit on such vectors and extending by density
proves \eqref{eq:comm} for $U_t^h$. In the anchored transform,
$e^{\ii\theta X_{\rm pos}}$ sends a section $g(k)$ to
$e^{\ii\theta X_0}g(k+\theta)$. Thus the difference in
\eqref{eq:comm}, conjugated fibrewise by $e^{\ii kX_0}$, is
$\widetilde U_t(k+\theta)-\widetilde U_t(k)$. The bound holds
almost everywhere and then everywhere by strong continuity on each
vector. Here $k$ can be lifted to the real line.

If $f\in\Dom\widetilde A(k)$, the time difference quotient at $k'$
is bounded in norm as $t\to0$ by the estimate just obtained.
Fatou's lemma applied to $|e^{\ii t\omega}-1|^2/t^2$ gives a finite
second spectral moment, hence domain membership. Interchanging $k,k'$ gives equality of domains.
Taking the difference quotient on this domain proves \eqref{eq:gen}.
Only real wave numbers are required.
\end{proof}

\subsection{The current vector and removal of the truncation}

Write $J_h=-F_{h,0}u_1$ with $F_{h,j}=\partial_d V_h(x_j)$.
Both factors are centred, the first by integration by parts. Thus
$J_h$ is anchored at zero and its original section is constant.
On this block the negative part of $X_0$ is uniformly bounded, and
$\log_+ y\le C\sqrt y$. The moment bounds after
\eqref{eq:trunctail} give
\[
 \|\mathsf B^{1/2}J_h\|_{2,\ord}^2
 =\E|\nabla F_{h,0}|^2\,\E u_1^2+
      e\Lambda^2\,\E|F_{h,0}|^2/m_1^2\le C_D\Lambda^2 .
\]
It follows that
$\|(e^{\ii kX_0}-1)J_h\|\le |k|\|X_0J_h\|\le C_D\Lambda |k|$.
The normalized resolvent is a contraction. Use the resolvent
identity in the common domain of Lemma \ref{lem:gauge}, and then
$b/|b-\ii\omega|\le (b/s)s/|s-\ii\omega|$, to obtain
\begin{align}
 D^h_{b,k}(J_h)
 &\le (1+C_D\Lambda|k|/b)D^h_{b,0}(J_h)+C_D\Lambda|k|\notag\\
 &\le (1+C_D\Lambda|k|/b)(b/s)D^h_{s,0}(J_h)
                      +C_D\Lambda|k| .\label{eq:truncres}
\end{align}

We compare scalar correlations to return to the original equilibrium
space. For any prescribed $B>0$ choose the constant in $h$ small
enough that, uniformly in $|t|\le L^3$ and $k$,
\begin{equation}\label{eq:compare}
 \big|\langle J(k),U_t(k)J(k)\rangle
 -\langle J_h(k),U_t^h(k)J_h(k)\rangle\big|\le C_B L^{-B}.
\end{equation}
Here and below the choice also determines the constants in
\eqref{eq:truncres}. To verify \eqref{eq:compare}, expand each
correlation in spatial translates. Put $R=\lceil L^6\rceil$.
For distances at most $R/4$ evaluate both observations in the same
periodic box of radius $R$. The error per translate is smaller
than any prescribed inverse power of $L$ by \eqref{eq:local}.
For the truncated flow the same iteration in the weighted
coordinate differences has rate $C_D\Lambda$ globally, with boundary
moments controlled by stationarity. Its tail at distance $m$ is
bounded by a polynomial times $2^{-cm}\exp(C_D\Lambda |t|)$
for $m\ge R/4$. For larger spatial translates in each correlation,
use a box of radius less than half the distance for the evolved
field. The resulting covariance vanishes by independence, and the
errors sum to an arbitrarily small inverse power by the same bounds.

The two product laws in the common box can be coupled to coincide
on the core initially except with probability $O(R e^{-c/h^2})$.
Indeed their conditional laws on the core agree cell by cell.
For the original trajectories impose the energy event and time
grid used in Section \ref{sec:flows}, now with threshold $2h$.
The probability of leaving the core before $L^3$ in either time
direction is bounded by a fixed polynomial in $L$ times
$e^{-c'/h^2}$ plus $O(e^{-cR})$. Until that exit the two dynamics
and currents coincide. Fourth moments and Cauchy--Schwarz on the
failure event, summed over $O(R)$ translates, give
\eqref{eq:compare} by decreasing the constant in $h$.

At any $k$ the square of $D_{b,k}$ is the real part of the
correlation integrated against $b e^{-bt}\dd t$. The contribution
from $t>L^3$ is $O(e^{-L})$ since $b\ge s\ge L^{-2}$ and the
initial fibre norms are bounded. Take $B$ large enough to allow for
the square root and the factor $(b+C_D\Lambda|k|)/s$ in
\eqref{eq:truncres}. The identity $D_{s,0}(J)=\sqrt{sK_J(s)}$
now proves \eqref{eq:transfer}. In particular no uniform bound on
the derivative of the untruncated flow has been assumed.

For $Y=J$, both time kernels in $N_T$ and $T^{-1}Y_T$ have Fourier
transforms bounded by $C/(1+T|\omega|)$, by integration by parts.
Take $b=1/T$ in \eqref{eq:transfer}, allowed by \eqref{eq:scales}
for large $L$. With $\mathcal R_s=1+\sqrt{K_J(s)/s}$ this gives
\begin{equation}\label{eq:cost}
 \|N_T(k)\|+T^{-1}\|Y_T(k)\|
 \le C\,\frac{\lambda(L)}{L}(1+L|k|)\mathcal R_s .
\end{equation}
We also have $\|Y_T(k)\|\le CT$ by unitarity.

\section{Small wave numbers for hard points}\label{sec:anchor}

For the hard gas write $w=\lambda_{\rm h}(L)$.
A short-window observation below means a centred function of a
fixed local record over a bounded time interval, having all the
fixed moment and box approximation bounds in Section \ref{sec:flows}.
This includes the unit-time collision current defined below.
The following estimate allows discontinuous tests of growing support.

\begin{lemma}\label{lem:anchor}
Fix $q>0$. Suppose $f_L$ is supported on $[0,n]$, $n\le L^q$,
integrates to zero in cell 0 with the other cells held fixed,
and $\|f_L\|_{4,\ord}\le L^q$. Identify it with its constant
section in $\cH$. For $|t|\le w$,
\begin{equation}\label{eq:anchor}
 \|(U_t(k)-U_t(0))f_L\|
 \le C_{D,q}|k|w^2\|f_L\|+O_{D,q}(L^{-D})
\end{equation}
for any fixed $D>0$.
\end{lemma}

\begin{proof}
First consider any input interval of length at most
$L^q+10r+10$ with buffers of $r$ cells, where $r\ge C_q w^2$.
The exact comparison in Section \ref{sec:exact} holds up to time
$w$ with failure probability at most $Ce^{-cr}$. In fact take
$V_*=c_1 r/w$ with small $c_1$ so that the length criterion holds
except with probability $Ce^{-c_2r}$. The remaining cost from
\eqref{eq:speed} is at most
\[
 C(L^q+Cr)(1+w)\exp(-c_3r^2/w^2).
\]
For large enough $C_q$ this is exponentially small in $r$, and
the successive doubled buffers give a summable tail. Thus the
evolution of any fourth-integrable function of that interval admits
a box approximation in ordinary second norm with error at most
$Ce^{-cr}$ times its fourth norm, by stationarity of both systems.
We can change the positive constants in the exponential throughout.

Put $g=U_t f_L$. The projection onto anchors $<-r$ has second norm
at most $Ce^{-cr}\|f_L\|_{4,\ord}$ by the preceding approximation.
The other tail requires a different argument. Projection onto
anchors $\ge r$ is conditional expectation given the cells $\ge r$.
Replace that projection by
$g_r=\E(g\mid\text{cells in }[r,n+2r])$. Their difference has the
same small bound, since the projections agree on the approximation
supported on $[-r,n+r]$. Orthogonality and reversibility of time
evolution as a group give
\[
 \|g_r\|_{2,\ord}^2
   =\langle U_{-t} g_r,f_L\rangle_{\ord}
   \le C e^{-cr}\|f_L\|_{4,\ord}^2 .
\]
Indeed the backward evolution admits an approximation with buffer
$\lfloor r/2\rfloor$, after increasing $C_q$ if necessary. It
misses cell 0 entirely and hence pairs to zero with $f_L$.
Conditional expectation contracts the fourth norm. This controls
the possibility that the first occupied cell disappears far into
the original support.

Sum the individual anchor norms beyond $r_0=\lceil C_{D,q}w^2\rceil$
using the two tail bounds at all larger radii. The sum is
$O_{D,q}(L^{-D})$. The remaining section is a Hilbert-valued
trigonometric polynomial of degree at most $r_0$ and supremum norm
at most $\|f_L\|+O_{D,q}(L^{-D})$ by fibre unitarity. For completeness, apply a unit linear functional and multiply the
resulting Laurent polynomial by $\zeta^{r_0}$ for $\zeta=e^{\ii k}$.
The polynomial of degree at most $2r_0$ so obtained is bounded on
$|\zeta|\le 1+1/r_0$ by $e^2$ times the original supremum, by the
maximum principle inside the unit circle and its application to the
reversed polynomial outside. Cauchy's estimate on a circle of radius
$1/r_0$ around a point of the unit circle, followed by differentiation
of the prefactor, bounds the original derivative by $C r_0$ times
the supremum. Taking the supremum over the functionals gives the
vector bound. Reserving an extra
power of $L$ in the tail proves \eqref{eq:anchor}.
\end{proof}

\subsection{A resolvent vector as the test}

Let $Y$ be a short-window observation and
$H_s=(s-A(0))^{-1}Y(0)$. We claim \eqref{eq:anchor} with $H_s$ in
place of $f_L$. In its Laplace integral the tail past $L^3$ has norm
at most $s^{-1}e^{-sL^3}\|Y(0)\|$. For the remaining integral use a
single box of radius $\lceil L^5\rceil$ for the whole record, including
the bounded observation window. By \eqref{eq:local} and
\eqref{eq:size} the resulting error in the zero fibre is smaller than
any prescribed inverse power. The centred ordinary integral in this
box has fourth norm at most $CL^3$. Its component with leftmost
occupation $n$ is the difference of the conditional expectations
on cells $\ge n$ and $\ge n+1$. Move each component back to anchor
zero and sum. This is the zero-fibre image of the box integral,
supported on $[0,2\lceil L^5\rceil+O(1)]$, centred in cell zero
and of fourth norm at most $CL^8$. Lemma \ref{lem:anchor} applies
with a fixed larger $q$. The errors on both sides are controlled
by unitarity. The same argument works for $Y(0)$, and
$\|Y(k)-Y(0)\|\le C|k|$ by the summable first moment of its anchor
norms.

For $0\le z\le w$ the resolvent equation yields
\[
 \int_0^z U_t(0)Y(0)\dd t
  =(1-U_z(0))H_s+s\int_0^z U_t(0)H_s\dd t .
\]
In the left side and the first endpoint term change the wave number
using \eqref{eq:anchor}. For the other term use unitarity. We get
\begin{align*}
 &\norm{\int_0^z U_t(k)Y(k)\dd t-(1-U_z(k))H_s}\\
 &\hspace{12mm}\le C|k|w^2(\|H_s\|+w)+sw\|H_s\|+O_D(L^{-D}).
\end{align*}
Split any interval of length at most $T=c_*L/w$ into at most
$1+T/w$ pieces of length at most $w$. Multiply each identity by
the true fibre group at the start of the piece. The endpoint terms
telescope. Since $sT$ is bounded, this gives
\begin{equation}\label{eq:hardtransfer}
 \sup_{0\le z\le T}\norm{\int_0^z U_t(k)Y(k)\dd t}
 \le C(1+L|k|)\bigl(\sqrt{K_Y(s)/s}+w\bigr).
\end{equation}
Using the terminal value for $N_T$ and integrating the primitives
for $Y_T$, we obtain \eqref{eq:cost} with
$\lambda(L)=w$ and $\mathcal R_s=1+w+\sqrt{K_Y(s)/s}$.
Again $\|Y_T(k)\|\le CT$. The periodic boxes served only to control
errors. No concatenation of box evolutions was used.

\section{Product bounds for spatially separated factors}\label{sec:products}

For centred inputs $v,z$ and a finite sequence $g$ write
\[
 \cB_g(v,z)=\left(\sum_n g_n v\,\Trn^n z\right)(0)\in\cH .
\]
Here the argument $(0)$ means the zero fibre of the centred product.
All products are formed before taking that fibre. The notation
$\widehat g(k)=\sum_n g_ne^{\ii nk}$ uses the same sign as the
anchor transform.

\begin{lemma}\label{lem:two}
Suppose $v,z$ are supported in $[-L/10,L/10]$ and $g$ is supported
either on $L/2\le n\le3L$ or on $-3L\le n\le-L/2$. Then
\begin{equation}\label{eq:two}
 \|\cB_g(v,z)\|^2=
  \int_{-\pi}^{\pi}|\widehat g(k)|^2
       \|v(-k)\|^2\|z(k)\|^2\,\frac{\dd k}{2\pi}.
\end{equation}
For the fibre at $\kappa$ replace $-k$ by $\kappa-k$.
\end{lemma}

\begin{proof}
For positive separations compare $v\Trn^n z$ with
$\Trn^j(v\Trn^m z)$. Expand into nonempty occupied sets for each
factor. A nonzero pairing requires identical unions. The leftmost
occupied cells are both in the two $v$ blocks, so $|j|\le L/5$.
For these displacements the two $v$ blocks taken together are
disjoint from the two $z$ blocks taken together. The pairing
therefore equals
$\langle v,\Trn^j v\rangle_{\ord}
  \langle z,\Trn^{j+m-n}z\rangle_{\ord}$.
For larger $|j|$ this product also vanishes. For negative separations
use the rightmost occupied cells of the $v$ blocks. Fourier summation
in $j,m,n$ proves the formula. Opposite signs of separation may be
estimated separately by the triangle inequality.
\end{proof}

\begin{lemma}\label{lem:short}
For fixed centred local fields or short-window observations $v,z$
with fourth-norm approximations of every inverse power,
\begin{equation}\label{eq:short}
 \sup_\kappa\norm{\left(\sum_n g_n v\,\Trn^n z\right)(\kappa)}
 \le C_{v,z}\|g\|_{\ell^2}.
\end{equation}
The constant is uniform for families with uniform such bounds.
\end{lemma}

\begin{proof}
For centred fields of radius $R\ge1$ use the preceding factorization
for $n>10R$ and $n<-10R$. Its proof needs no upper bound on the
separation. By \eqref{eq:size} and Parseval each side costs at most
$C(1+R)\|v\|_{2,\ord}\|z\|_{2,\ord}\|g\|_{\ell^2}$.
For $|n|\le10R$ each product costs at most
$C\sqrt{1+R}\|v\|_{4,\ord}\|z\|_{4,\ord}$ by \eqref{eq:size}.
Cauchy--Schwarz in $n$ gives another factor $C\sqrt{1+R}$.
Expand both inputs in centred dyadic differences and take the larger
radius for each pair. The fourth-norm tails sum even with the
linear factor in that radius.
\end{proof}

We record the error convention for later uses of \eqref{eq:two}.
Suppose one or both factors are localized on intervals of radii at
most $L/10$ with fourth-norm errors of arbitrary inverse power,
also on dyadic enlargements, and the factors have fourth norms
bounded by a fixed power of $L$. For $|n|\le3L$ a product difference
at radius $R\gtrsim L$ has fibre norm at most $C\sqrt{R+L}$ times
the ordinary fourth-norm error of one factor times the fourth norm
of the other. This follows by subtracting the two products, using
H\"older and \eqref{eq:size}. Summing first with $\sum_n|g_n|$
of polynomial size and then over dyadic radii leaves an error
$O_D(L^{-D})$ of any prescribed order if the initial precision was
large enough. The single-factor fibre errors obey the same rule.
Thus one may use \eqref{eq:two} on the localized factors and the
bounds for the original factors on its right. When their supports
are separated by order $L$, these products pair to zero with any
fixed local test at zero fibre, up to the same error. In fact a
translate of the test cannot meet both blocks and the missed block
is centred.

\section{A virial identity for the pressure}\label{sec:virial}

Put
\begin{equation}\label{eq:G}
 a=3\tau/\ell,\qquad b=-2/\ell,\qquad G=aR+bE,\qquad
 \Delta_-=1-\Trn^{-1},\quad\Delta_+=\Trn-1 .
\end{equation}
The letter $b$ will henceforth denote the coefficient in \eqref{eq:G}.
Define the within-cell positions and the centre of mass relative to
the first particle by
\[
 \delta_{ji}=\sum_{k<i}x_{jk},\qquad
 I_j^p=\sum_i p_{ji}\delta_{ji},\qquad
 d_j=M^{-1}\sum_i m_i\delta_{ji}.
\]
Thus $\dot d_j=P_j/M-u_j$, including in the integrated sense for
hard points. We distinguish the scalar $d$ counting particles
from the field $d_j$. For an integer $H\ge1$ set
\begin{align}
 L_j&=\sum_{h=1}^H\left(1-\frac{h-1}{H}\right)R_{j-h},&
 \bar v_j&=H^{-1}\sum_{h=1}^H v_{j-h}
       \quad\text{for any field }v .\label{eq:triangle}
\end{align}
Direct subtraction gives
$\dot L_j=u_j-\bar u_j$ and $L_{j+1}-L_j=R_j-\bar R_j$.
Use $B_j=P_j L_j+I_j^p$ and $G'=G+a\Delta_+d_0$.

\subsection{Smooth forces}

The identities $\sum_i x_i\partial_i U=-2U$ and
$\E\sum_i x_i\partial_i V=d$ give
$2\E(e_j+V(x_j))=3\tau\ell$. Indeed the latter integration by
parts reads $-2\E U+\tau\ell=d$ and $2\E e_j=d$. Since
$\delta_{j1}=0$, there is no incoming force in the derivative of
the position moment. Suppressing cell indices within the sums,
\begin{align}
 A I_j^p
 &=2e_j-P_j u_j-\sum_i x_{ji} F_{ji}+(R_j+\ell)F_j\notag\\
 &=2E_j-3\tau R_j-P_j u_j+(R_j+\ell)F_j .\label{eq:I}
\end{align}
Define $D_j=(F_j L_{j+1})^\circ$ and
$Z_j=P_j\bar u_j-F_j\bar R_j$. The conservation laws give
\begin{equation}\label{eq:conserve}
 AP=\Delta_- F,\qquad AR=\Delta_+ u,\qquad AE=-\Delta_- J .
\end{equation}
Using $L_j(F_j-F_{j-1})=\Delta_-D_j-(R_j-\bar R_j)F_j$
in $A(P_jL_j)$ yields
\begin{align}
 \ell(F-G)&=AB-\Delta_-D+Z,\label{eq:virial}\\
 A G'&=(a/M)\Delta_+P-b\Delta_-J .\label{eq:AG}
\end{align}
The latter equation uses the derivative of $d_0$. The precise
static pairing needed later follows from one-cell integration by
parts. Boundary terms vanish by the single-coordinate repulsions
and the pressure tail, and
\begin{equation}\label{eq:static}
 \E FR=1,\qquad \E FE=\E F=0,\qquad \E FG=a .
\end{equation}

\subsection{Hard contacts}

Use a superscript $\mathrm b$ for the impulse on the last bond of
a cell. We encode the signed transfers and their unit-window integrals by
\begin{align}
 \dd\cF_j&=\tau\dd t-\dd I_j^{\mathrm b},&
 \dd\cJ_j&=\dd C_j^{\mathrm b}-\tau u_{j+1}(t)\dd t,\notag\\
 F_j^\#&=\int_0^1\dd\cF_j,&
 J_j^\#&=\int_0^1\dd\cJ_j .\label{eq:collision}
\end{align}
The cumulative variables start at zero. All increments over
deterministic intervals are centred by \eqref{eq:flux}. Momentum
and kinetic energy change by incoming minus outgoing delivery.
Adding the pressure contribution to the stretch gives exactly
\begin{equation}\label{eq:hardcons}
 A P^\#=\Delta_- F^\#,\qquad A R^\#=\Delta_+ u^\#,\qquad
 A E^\#=-\Delta_-J^\# .
\end{equation}
For example, $\dd E_j=\dd C_{j-1}^{\mathrm b}-\dd C_j^{\mathrm b}
+\tau(u_{j+1}-u_j)\dd t$. Each left side of \eqref{eq:hardcons}
is an endpoint difference by \eqref{eq:sharp}.

In free flight $\dot I_j^p=2e_j-P_j u_j$. In a collision inside
the cell the exchanged momenta act at equal positions. Delivery at
the first particle has lever arm zero, and at an outgoing contact
$\delta_{jd}=R_j+\ell$. Consequently
\begin{align*}
 \dd I_j^p
 &=(2e_j-P_j u_j)\dd t-(R_j+\ell)\dd I_j^{\mathrm b}\\
 &=(2E_j-3\tau R_j-P_j u_j)\dd t+(R_j+\ell)\dd\cF_j .
\end{align*}
We used $\tau\ell=d$. The positions are continuous, so the product
rule for $P_jL_j$ has no simultaneous jump term. Write
\begin{align}
 D_j^\#&=\left(\int_0^1 L_{j+1}(t)\dd\cF_j(t)\right)^\circ,\notag\\
 Z_j^\#&=\int_0^1 P_j(t)\bar u_j(t)\dd t
                 -\int_0^1\bar R_j(t)\dd\cF_j(t).\label{eq:DZ}
\end{align}
Repeating the subtraction in \eqref{eq:virial} at the level of
measures gives
\begin{align}
 \ell(F^\#-G^\#)&=A B^\#-\Delta_-D^\#+Z^\#,\label{eq:hardvir}\\
 A(G')^\#&=(a/M)\Delta_+ P^\#-b\Delta_- J^\# .\label{eq:hardAG}
\end{align}
The first equation also shows that $Z^\#$ is centred. Subtraction
of the expectation in $D^\#$ does not change its spatial difference.

\subsection{Uniform costs of the pressure terms}

For smoothing conventions we use $v^\flat=v$ in the smooth chain
and $v^\flat=v^\#$ in the hard gas, with the definitions
\eqref{eq:collision} and \eqref{eq:DZ} for measures and their
products. Set $Y=J^\flat$. Equations
\eqref{eq:virial}--\eqref{eq:AG} and
\eqref{eq:hardvir}--\eqref{eq:hardAG} take the same form under this
convention. In both cases, uniformly in $k$,
\begin{equation}\label{eq:BDbound}
 \|B^\flat(k)\|+\|D^\flat(k)\|\le C\sqrt H,\qquad
 \|Z^\flat(k)\|\le C H^{-1/2}.
\end{equation}
For smooth forces the inputs of each product involving a sum
in \eqref{eq:triangle} are centred fixed local functions.
The weight vectors have second norms at most $\sqrt H$ and
$1/\sqrt H$, respectively. Lemma \ref{lem:short} applies, with
$I^p$ bounded separately. For contacts the products integrated in
ordinary time have the same estimates uniformly for $0\le t\le1$.
For a product integrated against a signed impulse, let $M_0(t)$
here denote either $\cF_0(t)$ or $C_0^{\mathrm b}(t)$. Then
\begin{equation}\label{eq:ibp}
 \int_0^1 R_n(t)\dd M_0(t)
 =R_n(1)M_0(1)-\int_0^1 M_0(t)(u_{n+1}(t)-u_n(t))\dd t .
\end{equation}
Each factor is centred and has uniform short-window bounds.
Lemma \ref{lem:short} applies to both terms. This proves
\eqref{eq:BDbound} without any second moment for an instantaneous
pulse. It also gives the requisite localization of $B^\flat,D^\flat,
Z^\flat$ when $H=\lfloor L/20\rfloor$. Outside their original support
of radius $H+O(1)$ allow a buffer $L/100$. The fourth-norm errors of
the products follow by using eighth moments for their factors, and
summing over at most $O(H)$ terms costs only a polynomial.

At zero wave number $P,R,E$ are conserved, by their integrated
equations and the continuity of the fibre representatives. Thus
$G^\flat(0)=G(0)$. Applying $s(s-A(0))^{-1}$ to the pressure identity
and using \eqref{eq:BDbound} yields
\[
 \|s(s-A(0))^{-1}(F^\flat(0)-G(0))\|
 \le C(s\sqrt H+H^{-1/2}).
\]
Taking $H$ of order $1/s$ identifies the zero-frequency projection
of $F^\flat(0)$ as $G(0)$, without classifying the full space of
conserved quantities.

\section{From the collision current to the particle current}\label{sec:conversion}

In this section all fields refer to hard points. The comparison
must include both the work term in \eqref{eq:collision} and the
momentum subtraction in \eqref{eq:Q}.

\begin{proposition}\label{prop:conversion}
For $0<s<1$,
\begin{equation}\label{eq:conversion}
 \left|\sqrt{K_Q(s)}-\ell\sqrt{K_{J^\#}(s)}\right|\le C .
\end{equation}
\end{proposition}

\begin{proof}
Let $\widetilde e_j=e_j-d/2$ and
$I_j^e=\sum_i(p_{ji}^2/(2m_i))\delta_{ji}$.
As in the momentum calculation, the only contact contribution to
its differential is the outgoing energy delivery,
\[
 \dd I_j^e=\left(\sum_i v_{ji}\frac{p_{ji}^2}{2m_i}
                   -u_j e_j\right)\dd t-(R_j+\ell)\dd C_j^{\mathrm b}.
\]
Add $\dd(L_j\widetilde e_j)$. After integration over the unit
window, the term $L_j(\dd C_{j-1}^{\mathrm b}-\dd C_j^{\mathrm b})$
has the same zero fibre as $(L_{j+1}-L_j)\dd C_j^{\mathrm b}$,
by common spatial translation of the first product. This accounts
for the sign of the $\bar R$ term below. The ordinary time terms
left by the two products contain $-(d/2)u_j-\bar u_j\widetilde e_j$.
Finally subtract $\eta M\dd d_j$, where
$\eta M=d/2+\ell\tau$ and $\dot d_j=P_j/M-u_j$.
Since $u_1$ and $u_0$ have the same zero fibre, the resulting
identity there is
\begin{align}
 Q^\#(0)-\ell J^\#(0)&=A(0)W_H^\#(0)+T_H(0),\label{eq:W}\\
 W_H&= I_0^e+L_0\widetilde e_0-\eta M d_0,\notag\\
 T_H&=\int_0^1\bar u_0(t)\widetilde e_0(t)\dd t+
                  \int_0^1\bar R_0(t)\dd C_0^{\mathrm b}(t).\notag
\end{align}
All translations of measure products here are translations of
their integrated observations. The fibre automatically discards
constants. By Lemma \ref{lem:short} and \eqref{eq:ibp},
$\|W_H^\#\|_{\rm tr}\le C\sqrt H$ and
$\|T_H\|_{\rm tr}\le C H^{-1/2}$.

For $H=\lceil 1/s\rceil$ apply $s(s-A(0))^{-1}$ to
\eqref{eq:W}. The right side is at most $C\sqrt s$ in norm since
$\|s(s-A(0))^{-1}A(0)\|\le s$ on its domain.
Replacing $Q^\#$ by $Q$ costs at most $Cs$, as
$Q^\#-Q=A\int_0^1(1-t)U_t Q\dd t$. Divide by $\sqrt s$ and
use the reverse triangle inequality and \eqref{eq:spectral}.
\end{proof}

\section{Quadratic test and the lower bounds}\label{sec:test}

The test uses the pressure relation on a length $H=\lfloor L/20\rfloor$
and the current decomposition \eqref{eq:NY} on the time scale
\eqref{eq:scales}. To keep the two roles of the currents distinct
write
\[
 \begin{array}{c|cccc}
 &\text{tested current }\mathcal A&Y&\lambda(L)&\mathcal R_s\\ \hline
 \text{inverse square}&J&J&\LogL&1+\sqrt{K_J(s)/s}\\
 \text{hard points}&Q&J^\#&\sqrt{\LogL}&
                 1+\sqrt{\LogL}+\sqrt{K_{J^\#}(s)/s}
 \end{array}
\]
The parameter $c_*$ in $T$ is fixed small enough for the finite
number of localization estimates used below.

\subsection{Size of the separated terms}

Take a real even $f\in C_c^\infty((-2,2))$ equal to 1 on $[-1,1]$,
and put
\begin{equation}\label{eq:weights}
 f_n=f(n/L),\qquad h_n=f_n-f_{n-1},\qquad h_n^+=h_{n+1}.
\end{equation}
For a first or second difference $g$ of $f_n$, or a bounded
translate thereof, write $r=1$ or $2$ for the order. Its support
lies in the two ranges of Lemma \ref{lem:two} for large $L$.
On either side separately, for any $m\ge0$,
\begin{equation}\label{eq:mult}
 |\widehat g(k)|\le C_m L^{1-r}(1+L|k|)^{-m}.
\end{equation}
Indeed the $\ell^1$ norm of its $m$-th difference is at most
$C_m L^{1-r-m}$ by the fundamental theorem of calculus. Cutting
the sides apart makes no new boundary terms since $g$ vanishes
in a neighbourhood of zero of width proportional to $L$.
Summation by parts and $|1-e^{\ii k}|\gtrsim |k|$ prove the claim.

When one factor is a fixed local or short-window input of uniformly
bounded fibre norm, the bound on $\|\cB_g\|$ is $C L^{1/2-r}$ times
the multiplier in \eqref{eq:table}.
\begin{equation}\label{eq:table}
\begin{array}{c|ccccc}
 \text{other factor}&B^\flat&D^\flat&Z^\flat&Y_T&N_T\\ \hline
 \text{multiplier}&\sqrt L&\sqrt L&L^{-1/2}&
       \min(\mathcal R_s,L)&\lambda(L)\mathcal R_s/L .
\end{array}
\end{equation}
A second fixed input has multiplier 1. In fact
$\int|\widehat g(k)|^2(1+L|k|)^2\dd k\le C L^{1-2r}$ by
\eqref{eq:mult}. Apply \eqref{eq:two}, \eqref{eq:BDbound} and
\eqref{eq:cost}, also using $\|Y_T(k)\|\le CT\le CL$.
The support radii after localization are below $L/10$ for each
factor. The error estimate following Lemma \ref{lem:short}
justifies the table for the true fields. Localization is used
only to estimate norms and pairings, after computing identities
in the actual group.

\subsection{The derivative and its cancellations}

Define a vector of the zero fibre by
\begin{equation}\label{eq:test}
 X=\cB_f(P^\flat,(G')^\flat)
   -\ell^{-1}\cB_h(B^\flat,(G')^\flat)
   -b\cB_{h^+}(P^\flat,Y_T).
\end{equation}
For each fixed $L,T,H$ the domain arguments of
Section \ref{sec:fibres} apply to all products in this expression.
The first term has norm $O(\sqrt L)$ by Lemma \ref{lem:short}.
The other two have norms $O(1)$ and $O(\sqrt L)$ by
\eqref{eq:table}. We claim
\begin{equation}\label{eq:testbounds}
 \|X\|\le C\sqrt L,\qquad
 \|A(0)X\|\le C\bigl(L^{-1}+\lambda(L)\mathcal R_s L^{-3/2}\bigr).
\end{equation}

To track the derivative, common translation at zero wave number
gives $\cB_f(\Delta_-v,z)=\cB_h(v,z)$,
$\cB_f(v,\Delta_+z)=-\cB_h(v,z)$ and
$\cB_f(v,\Delta_-z)=-\cB_{h^+}(v,z)$.
Consequently the derivative of the first term is
\[
 \cB_h(F^\flat,(G')^\flat)
 -\frac aM\cB_h(P^\flat,P^\flat)
 +b\cB_{h^+}(P^\flat,Y).
\]
In particular there is a current term even at zero external wave
number. Insert the pressure identity and $Y=AY_T+N_T$.
The derivatives of the other two terms in \eqref{eq:test} cancel
the terms containing $AB^\flat$ and $AY_T$. The full remainder is
\begin{align}
 A(0)X={}&\cB_h(G^\flat,(G')^\flat)
     -\frac aM\cB_h(P^\flat,P^\flat)\notag\\
 &+\ell^{-1}\bigl\{-\cB_h(\Delta_-D^\flat,(G')^\flat)
                    +\cB_h(Z^\flat,(G')^\flat)
                    -\cB_h(B^\flat,A(G')^\flat)\bigr\}\notag\\
 &+b\bigl\{\cB_{h^+}(P^\flat,N_T)
                    -\cB_{h^+}(AP^\flat,Y_T)\bigr\}.
 \label{eq:remainder}
\end{align}
For identical factors the weight can be symmetrized since
$\cB_g(v,v)=\cB_{g_{-\cdot}}(v,v)$. Evenness of $f$ gives
$h_n+h_{-n}=2f_n-f_{n-1}-f_{n+1}$.
The other contribution in the first line contains
$(G')^\flat-G^\flat=a\Delta_+d_0^\flat$.
Moving this difference onto $h$ gives order two as well.
Thus the first line has norm $O(L^{-3/2})$.

In the second line the first term has a second difference after
moving $\Delta_-$, and the third has one after substituting
$A(G')^\flat=(a/M)\Delta_+P^\flat-b\Delta_-Y$.
Each costs $O(L^{-3/2}\sqrt L)$. The middle term costs
$O(L^{-1/2}L^{-1/2})$. In the last line the $N_T$ term costs
$O(L^{-1/2}\lambda(L)\mathcal R_s/L)$, while
$AP^\flat=\Delta_-F^\flat$ moves an additional difference onto
$h^+$ and leaves a cost $O(L^{-3/2}\mathcal R_s)$.
This proves \eqref{eq:testbounds}.

\subsection{Pairing with the physical current}

Both correction terms in \eqref{eq:test} have separated supports
after localization. Their pairings with $\mathcal A(0)$ are
$O_D(L^{-D})$ by the product estimate. In the smooth case we may
also replace $G'$ by $G$ in the main term for this pairing.
Moving the difference onto $f$ puts the factors far apart.
For $\langle J(0),\cB_f(P,G)\rangle$ the only surviving relative
index is $n=-1$. Indeed $J=-F_0u_1$ has two centred factors on
distinct cells, so one test factor must be in each. Pairing $P$
with $F$ vanishes by independence and centring. The other assignment
gives, by \eqref{eq:static},
\begin{equation}\label{eq:contactsoft}
 \langle J(0),X\rangle=-\E(u_1P_1)\E(FG)+O_D(L^{-D})
                         =-a+O_D(L^{-D}).
\end{equation}

For hard points the integrated conservation laws yield
\[
 P^\#-P=\Delta_-Z_p,\qquad (G')^\#-G=\Delta_+Z_g ,
\]
where, with cumulative measures from time zero, one may take
\begin{align*}
 Z_p&=\int_0^1\cF_0(t)\dd t,\\
 Z_g&=\left(a\int_0^1(1-t)u_0(t)\dd t
       -b\Trn^{-1}\int_0^1\cJ_0(t)\dd t+a d_0^\#\right)^\circ .
\end{align*}
These are short-window fields. Replace first $P^\#$ and then
$(G')^\#$ by the bare fields in the pairing. In each error the
spatial difference moves onto $f$ and gives separated factors.
Only $n=0$ contributes to the bare pairing with $Q$. To compute it,
temporarily change the momentum variances to $z m_i$ in one cell.
Gaussian moments give
\[
 \E_z(QP)=(3d/2)z^2-\eta M z,\qquad
 \E(QP)=0,\qquad
 \E\bigl(QP(e_0-d/2)\bigr)=3d-\eta M=3d/2 .
\]
The last identity follows by differentiating the density at $z=1$.
Since the stretches are independent of momenta,
\begin{equation}\label{eq:contacthard}
 \langle Q(0),X\rangle=\E(QPG)+O_D(L^{-D})
                        =-3d/\ell+O_D(L^{-D}).
\end{equation}
Neither lower bound on the absolute pairing degenerates at equal
masses.

\subsection{Choice of scale}

Write $K=K_{\mathcal A}(s)$. Equations \eqref{eq:var},
\eqref{eq:testbounds}, \eqref{eq:contactsoft} and
\eqref{eq:contacthard} imply
\begin{equation}\label{eq:closure}
 1\le C K\left(sL+\frac{1}{sL^2}
            +\frac{\lambda(L)^2\mathcal R_s^2}{sL^3}\right).
\end{equation}
For the smooth chain $\mathcal R_s^2\le C(1+K/s)$.
For hard points Proposition \ref{prop:conversion} gives
$\mathcal R_s^2\le C(1+K)/s$ since $s\le L^{-1}$.
In particular in both cases the last term in parentheses is at most
$C\lambda(L)^2(1+K)/(s^2L^3)$.

Choose $\beta=2/5$ for smooth forces and $\beta=1/5$ for contacts,
and put
\[
 \rho=\log^\beta(2/s),\qquad
 L=\left\lceil s^{-4/5}\rho\right\rceil,\qquad
 z=Ks^{1/5}\rho .
\]
For all sufficiently small $s$ the range \eqref{eq:scales} holds,
and $\lambda(L)^2\asymp\rho^5$. The three coefficients
$sL$, $1/(sL^2)$ and $\lambda(L)^2/(s^2L^3)$ are comparable to
$s^{1/5}\rho$, $s^{3/5}\rho^{-2}$ and $s^{2/5}\rho^2$,
respectively. Since $s^{1/5}\rho\to0$, \eqref{eq:closure} implies
$1\le C(z+z^2)$. Nonnegativity gives a positive lower bound on $z$.
This proves \eqref{eq:hardbound} and \eqref{eq:softbound} for
every sufficiently small $s$, also when the current has a
zero-frequency atom. Equation \eqref{eq:conversion} now yields
$K_Q(s)/K_{J^\#}(s)\to\ell^2$.

\section{Time averages and periodic rings}\label{sec:ring}

\subsection{Accumulated currents}

For either tested current let
$\cI(u)=\int_0^u U_v(0)\mathcal A(0)\dd v$. Spectral integration
gives
\begin{equation}\label{eq:average}
 \frac1t\int_0^t\|\cI(u)\|^2\dd u
  =\int_{\R}\frac{2}{\omega^2}
       \left(1-\frac{\sin(t\omega)}{t\omega}\right)\dd\mu_{\mathcal A}(\omega)
  \asymp t K_{\mathcal A}(1/t).
\end{equation}
At $\omega=0$ the integrand is $t^2/3$. Taylor expansion near zero,
strict positivity away from zero and the bound on the sine at
infinity compare it on the whole line to
$t^2/(1+t^2\omega^2)$. Thus the left side is at least
$c t^{6/5}\log^{-\beta}(2+t)$ for large $t$, with $\beta$ as above.

For smooth forces one also has
\begin{equation}\label{eq:second}
 \sum_{j\in\Z} j^2\bigl(\Cov(E_j,U_uE)-\Cov(E_j,E)\bigr)
        =\|\cI(u)\|^2 .
\end{equation}
Indeed the correlations and their first two derivatives are
summable with this weight on compact time intervals by
\eqref{eq:local}. Move one derivative to the first argument by
stationarity and use $AE_j=J_{j-1}-J_j$ on both sides. With
$c_j=\Cov(J_j,U_u J)$ the second derivative of the summand before
the weight is $c_{j-1}-2c_j+c_{j+1}$. Summing gives $2[J,U_uJ]$.
This is also the second derivative of the right side. The initial
values and first derivatives vanish, using velocity reversal for
the first derivative on the left. The lower bound from
\eqref{eq:average} is a time-averaged statement.

\subsection{The two constraints on a hard-point ring}

Let $\cQ_N=\sum_{j=1}^N Q_j$ and denote its per-cell Laplace
integral in the unconditioned product state by $K_N^{\rm prod}$.
Write $K_N^{0,*}$ for the integral after fixing only the total
momentum at zero. In both conditioned ensembles the subtraction
in \eqref{eq:Q} sums to zero. In this subsection $i$ runs over all
$Nd$ particles, with the masses repeated periodically.

In the product state decompose $v_i=v_i^0+u$, where $u$ is the
centre-of-mass velocity. Gaussian orthogonality makes
$u\sim\mathcal N(0,1/(NM))$ independent of the zero-momentum
velocities $v_i^0$. All collision times and stretches are unchanged
by this shift, and the velocities at later times have the same
decomposition. With $\cE^0=\sum_i m_i(v_i^0)^2/2$, expansion gives
\[
 \cQ_N=\sum_i \frac{m_i(v_i^0)^3}{2}
       +u(3\cE^0-3Nd/2)+(NM/2)u^3 .
\]
The last two terms are time invariant and jointly orthogonal to
the first at every time lag by oddness in $u$. They have bounded
second norm uniformly in $N$, since $2\cE^0$ is chi-squared with
$Nd-1$ degrees of freedom. Therefore
\begin{equation}\label{eq:com}
 0\le K_N^{\rm prod}(s)-K_N^{0,*}(s)\le C/(Ns).
\end{equation}

Put $Z=\cL/(N\ell)$. The change to total length and proportions
in the exponential product density shows that $Z$ is independent
of the normalized gaps and all velocities, with mean 1 and variance
$1/(Nd)$. Multiplying all stretches by $Z$ multiplies all flight
times by $Z$, without changing the sequence of velocities. This gives
\begin{equation}\label{eq:length}
 K_N^{0,*}(s)=\E_Z Z K_N^0(sZ),\qquad
 |K_N^{0,*}(s)-K_N^0(s)|\le C N^{-1/2}K_N^0(s).
\end{equation}
Indeed the ratio of the two spectral kernels at frequency $\omega$
is $Z^2(s^2+\omega^2)/(s^2Z^2+\omega^2)$, between
$\min(1,Z^2)$ and $\max(1,Z^2)$. Use
$\E|Z^2-1|\le C/\sqrt N$. The conditioned stationary groups can
equivalently be defined using these scalings. Disintegrate the
invariant law over conserved length and total momentum and use
the common velocity shift and length rescaling to carry regular
trajectories and invariance from almost every parameter value to
the prescribed ones.

\subsection{Taking limits in the correct order}

Let $C_N(t)=N^{-1}\E(\cQ_N U_t\cQ_N)$ in the product ring and
$C_\infty(t)=[Q,U_tQ]$. For each $D>0$ we have
\begin{equation}\label{eq:ringwindow}
 \sup_{|t|\le T_N}|C_N(t)-C_\infty(t)|\le C_D N^{-D},
 \qquad T_N=c_D N/\sqrt{\log(2+N)} .
\end{equation}
Expand the ring covariance in shortest signed cell displacements.
For distances at most $N/3$ localize the evolved field with buffer
$\lfloor N/8\rfloor$ and use a common segment of the line and ring
containing the initial test and that buffer. Section \ref{sec:exact} applies in both
volumes for small $c_D$. Beyond $N/3$ the ring approximation is
independent of the test. On the line use a quarter of each distance
as buffer. Its time window covers $T_N$, and errors of order
$O(|j|^{-D-2})$ sum to the required bound.

Independence at time zero gives $|C_N(t)|\le C_N(0)=\E Q^2$.
Dominated convergence and \eqref{eq:com}--\eqref{eq:length} prove
\eqref{eq:ring} at fixed $s$. For the ring use \eqref{eq:average}
with the ordinary squared norm divided by $N$. Integrating
\eqref{eq:ringwindow} twice bounds the error in the average at
$T_N$ by $C_D T_N^2 N^{-D}$, giving
\[
 K_N^{\rm prod}(1/T_N)\ge
 cT_N^{1/5}\log^{-1/5}(2+T_N).
\]
The $O(T_N/N)$ momentum error and relative $O(N^{-1/2})$ length
error preserve this bound for $K_N^0$ up to a constant. For
$0<s\le1/T_N$ the spectral kernel gives
$K_N^0(s)\ge s T_N K_N^0(1/T_N)$. At $s=1/N$ this yields
$N^{1/5}\log^{-4/5}(2+N)$ up to a constant.

\subsection{Energy conditioning}

In the zero-momentum subspace the mass-weighted Gaussian is isotropic
in $\nu=Nd-1$ dimensions. Its velocities equal those on the shell
of energy $\nu/2$ times an independent $\alpha$, with
$\alpha^2\sim\chi_\nu^2/\nu$. Time accelerates by $\alpha$ and the
current scales by $\alpha^3$. As for length, disintegration gives
\[
 K_N^0(s)=\E_\alpha\,\alpha^5 K_N^{\rm shell}(s/\alpha).
\]
The spectral kernel ratio lies between $\alpha^4$ and $\alpha^6$.
For $j=2,3$ use $\E\alpha^{2r}=\prod_{i=0}^{r-1}(1+2i/\nu)$ at
$r=j,2j$ to get $\E|\alpha^{2j}-1|\le C N^{-1/2}$. This bounds the
relative error uniformly in $s$. For shell energy $Nd/2$ the extra
factor $\nu/(Nd)$ in $\alpha^2$ preserves the estimate, completing
Theorem \ref{thm:hard}.

\section*{Author contributions and AI disclosure}
Zhonghan Wang conceived and led the research, defined the objectives and verification standards, and takes full responsibility for the manuscript. AI assistance (OpenAI Codex) was used for mathematical derivation, literature checking, numerical and symbolic calculations, drafting, and internal verification. Independent cross-model verification and prior-art checking were conducted using Google Gemini.

\end{document}